\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage{amssymb,booktabs,graphicx,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An Integrating Factor Immersed Interface Method for Advection-Diffusion Equations with
 Nonhomogeneous Jump Conditions},pdfauthor={Ran Bi, Jun Yan}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}{Proposition}[section]
\theoremstyle{definition}

\newtheorem{example}{Example}[section]
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}
\newcounter{Algctr}[section]
\renewcommand{\theAlgctr}{\thesection.\arabic{Algctr}}
\newenvironment{FloatAlgo}[1]{\refstepcounter{Algctr}\begin{table}[!t]\small
 \noindent\textsc{Algorithm \theAlgctr.} #1\\[-4pt]\rule{\textwidth}{0.6pt}}{\rule{\textwidth}{0.6pt}\end{table}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\jump}[1]{[#1]}
\newcommand{\bx}{\boldsymbol{x}}
\newcommand{\bX}{\boldsymbol{X}}
\newcommand{\bc}{\boldsymbol{c}}
\newcommand{\bn}{\boldsymbol{n}}
\newcommand{\bt}{\boldsymbol{\tau}}
\newcommand{\Lop}{\mathcal{L}}
\newcommand{\tran}{^{\mathsf T}}
\newcommand{\half}{\tfrac12}

\begin{document}

\title[Integrating factor immersed interface method]{An Integrating Factor
Immersed Interface Method for Advection-Diffusion Equations with
Nonhomogeneous Jump Conditions}

\author{Ran Bi}
\thanks{Corresponding author: Ran Bi (ran.bi@sas.com).}
\address{SAS Institute Inc., Cary, NC 27513, USA.}
\email{ran.bi@sas.com}
\author{Jun Yan}
\address{Alibaba Group, China.}
\email{junyanzmg@gmail.com}

\begin{abstract}
We develop and analyze a Cartesian-grid finite difference method for two-dimensional advection-diffusion-reaction
equations with discontinuous coefficients and prescribed solution and flux jumps across a curved interface.
At regular grid points away from the interface, the equation is multiplied along each grid line by an integrating
factor and discretized in self-adjoint form. This discretization uses only half-cell integrals of the
advection-to-diffusion ratio and yields a matrix $-A$ that is an M-matrix for every mesh size in the absence of an
interface. At irregular grid points adjacent to the interface, we construct a nine-point immersed interface stencil
whose weights solve a small constrained least-distance problem enforcing sign conditions. On sufficiently fine grids,
this problem is solvable for every position of the interface relative to the grid, ensuring that $-A$ is an M-matrix
and that the method achieves second-order accuracy in the maximum norm with an error constant independent of the
interface position. When the mesh P\'eclet number is large, adding numerical diffusion at selected irregular points
restores the sign conditions provided the grid resolves the interface and the diffusion coefficient. Numerical
experiments across 25 interface positions, including a nonconvex interface and a boundary-layer problem, confirm the
theoretical analysis and compare the scheme with central and upwind discretizations.
\end{abstract}


\maketitle

\section{Introduction}\label{sec:intro}

Advection-diffusion equations with discontinuous coefficients arise in many applications,
such as heat conduction in composite materials and solute transport in layered porous media.
Let $\Omega\subset\R^2$ be a rectangular domain divided by a smooth closed curve $\Gamma$
into an interior subdomain $\Omega^-$ and an exterior subdomain $\Omega^+$. We consider the
boundary value problem
\begin{equation}\label{eq:2d}
 \Lop u:=\nabla\cdot(\beta\nabla u)-\bc\cdot\nabla u-\sigma u=f
 \quad\text{in }\Omega\setminus\Gamma,
\end{equation}
with velocity $\bc=(c_1,c_2)$, Dirichlet boundary data $u=u_D$ on $\partial\Omega$, and the
interface jump conditions
\begin{equation}\label{eq:jumps}
 \jump{u}=w,\qquad \jump{\beta\,\partial_{\bn}u}=v\qquad\text{on }\Gamma .
\end{equation}
Here $\jump{q}=q^+-q^-$ denotes the jump across $\Gamma$, where $q^\pm$ are the limiting values
from $\Omega^\pm$, and $\bn$ is the unit normal to $\Gamma$ pointing into $\Omega^+$. We assume
that $\beta\ge\beta_{\min}>0$ and $\sigma\ge0$, and that $\beta$, $\bc$, $\sigma$, and $f$ are
smooth on each subdomain up to $\Gamma$ while possibly jumping across it. Homogeneous jump
conditions ($w=0$, $v=0$) correspond to a passive interface, whereas nonzero $w$ and $v$ model
effects such as a double layer or an interfacial source. Note that an implicit time
discretization of the corresponding parabolic equation produces a problem of the form
\eqref{eq:2d}--\eqref{eq:jumps} at each time step.

Solving \eqref{eq:2d}--\eqref{eq:jumps} numerically on a fixed Cartesian grid presents two main
difficulties. First, standard finite difference stencils lose accuracy near $\Gamma$ because the
solution and its derivatives are discontinuous there. The immersed interface method (IIM) of
LeVeque and Li \cite{LeVequeLi1994,LiIto2006} retains a uniform Cartesian grid and modifies the
difference equations only at irregular grid points whose stencil crosses $\Gamma$, using local
Taylor expansions on both sides of $\Gamma$ coupled through the jump conditions and the PDE.
Convergence of the IIM was analyzed in \cite{HuangLi1999}, and Beale and Layton
\cite{BealeLayton2006} established second-order convergence in the maximum norm for the Poisson
equation with corrected right-hand sides. Li and Ito \cite{LiIto2001} enforced sign conditions on
the irregular-point stencils to preserve a discrete maximum principle; however, their
two-dimensional convergence proof requires a geometric condition on the position of $\Gamma$
relative to the grid (see the discussion in \cite{BealeLayton2006}). Among recent developments
for elliptic interface problems, Weynans \cite{Weynans2026} proved second-order convergence in
one dimension and first-order convergence for a simplified two-dimensional Cartesian scheme with
auxiliary interface unknowns, Zhou \cite{Zhou2026} proved second-order maximum-norm convergence
in two and three dimensions for piecewise constant coefficients without advection using the
normal-derivative jump as an auxiliary unknown, and Chou and Nyadjo Fonga
\cite{ChouNyadjoFonga2026} analyzed one-dimensional conservative schemes and coordinate-aligned
interfaces. Nonhomogeneous jump conditions have also been treated via finite element methods
\cite{GongLiLi2008,ChenLiPan2026} and a modified harmonic averaging scheme \cite{PanXuLi2026}.
For problems with advection, Adams and Li \cite{AdamsLi2002} combined the IIM for diffusion with
an explicit treatment of the first-order terms, Liu and Zheng \cite{LiuZheng2013} developed an
alternating direction scheme, and central differencing for advection at regular points was used
in \cite{Aljahdaly2014,UhZapata2025}.

The second difficulty stems from advection. On a grid of spacing $h$, when the mesh P\'eclet
number $h\abs{\bc}/\beta$ is large (for constant coefficients, when $h\abs{c_i}/\beta>2$ for some
$i$), central differences violate the discrete maximum principle and can produce spurious
oscillations near layers, whereas standard upwind differences are only first-order accurate.
Exponentially fitted schemes \cite{AllenSouthwell1955,Ilin1969,ScharfetterGummel1969} preserve a
discrete maximum principle and capture exponential layer profiles; see
\cite{KelloggTsan1978,RoosStynesTobiska2008} for their analysis, and \cite{deFalcoORiordan2011}
for uniformly convergent methods on layer-adapted meshes with discontinuous coefficients.

In this work we combine an exponentially fitted discretization at regular points with a
sign-preserving IIM at irregular points. Along each grid line, multiplying the one-dimensional
advection-diffusion operator by an integrating factor $Q$ satisfying $Q'=-(c/\beta)Q$ (where $c$
is the velocity component along the line) transforms it into the self-adjoint form $(Q\beta u')'$.
Applying a conservative three-point discretization and normalizing by the cell average of $Q$
yields positive stencil weights for every mesh size and requires only half-cell integrals of
$c/\beta$. Although an integrating factor was combined with the IIM in the first author's
dissertation \cite{Bi2020}, the cell-average normalization, the irregular-point formulation, and
the convergence analysis presented here are new. Specifically, the regular-point equations are
assembled direction by direction for an arbitrary velocity field; in the absence of an interface,
the resulting matrix $-A$ is a nonsingular M-matrix for every mesh size and the scheme is
second-order accurate (Theorem~\ref{thm:reg2d}). At each irregular point, we derive the local
interface jump relations for a curved interface with variable coefficients and advection
(Lemma~\ref{lem:rel2d}), pose the difference equation at the grid point itself rather than at the
interface, and determine the nine stencil weights by solving a small least-distance problem with
nonnegativity constraints (Section~\ref{sec:irr2d}). We prove that on sufficiently fine grids this
constrained problem is solvable for every interface position with uniformly $O(h^{-2})$ weights
(Proposition~\ref{prop:solv}), so that $-A$ is an M-matrix, and that the scheme is second-order
accurate in the maximum norm despite the first-order truncation error at irregular points, with
an error constant independent of the interface position and without any restriction on how
$\Gamma$ intersects the grid (Theorem~\ref{thm:conv2d}). When the grid resolves $\Gamma$ and
$\beta$ but the mesh P\'eclet number is large, adding numerical diffusion of size at most
$O(h\abs\bc+h^2\sigma)$ at irregular points restores the sign conditions (Remark~\ref{rem:peclet}).

Because the constants in our estimates depend on $\beta_{\min}$, the convergence bounds are not
uniform in the small-diffusion limit. In particular, if $\beta$ is small on one side of $\Gamma$
and the flow is directed from that side toward the interface, an interior layer may form along
$\Gamma$; since the irregular-point stencils rely on local Taylor expansions, such a layer cannot
be represented unless it is resolved by the grid.

The rest of the paper is organized as follows. Section~\ref{sec:method} presents the
discretization at regular and irregular points together with implementation details.
Section~\ref{sec:analysis} establishes M-matrix stability, solvability of the least-distance
problem, and second-order convergence in the maximum norm. Section~\ref{sec:num} reports
numerical experiments, and Appendix~\ref{app:flat} contains the proof of the straight-interface
lemma used in Section~\ref{sec:solv}.

\section{The method}\label{sec:method}

Let $\Omega=(a,b)\times(a',b')$ be covered by a uniform Cartesian grid
$(x_i,y_l)=(a+ih,a'+lh)$ with mesh size $h$, where $(b-a)/h$ and $(b'-a')/h$ are integers, and
let $\Gamma\subset\Omega$ be a smooth closed curve. Points on $\Gamma$ are assigned to
$\Omega^-$, so $u(P)$ denotes the limit from $\Omega^-$ when $P\in\Gamma$. An interior grid point
is called \emph{regular} if the line segments connecting it to its four neighbors do not
intersect the opposite subdomain, and \emph{irregular} otherwise.

\subsection{Regular points}\label{sec:reg}

We first consider one grid line, say $y=y_l$, and write $u$, $\beta$ and $c$ for the restrictions of $u$, $\beta$ and
$c_1$ to this line. If $Q>0$ satisfies $Q'=-(c/\beta)Q$, then
\begin{equation}\label{eq:if}
 Q\bigl[(\beta u')'-cu'\bigr]=(Q\beta u')' .
\end{equation}
Let $(x_i,y_l)$ be a regular point and $x_{i\pm1/2}=x_i\pm h/2$. We integrate \eqref{eq:if} over the cell
$(x_{i-1/2},x_{i+1/2})$, approximate the fluxes $Q\beta u'$ at its endpoints by central differences, and divide by $\int Q$.
This gives the approximation
\begin{equation}\label{eq:scheme}
 (D_hU)_i=\frac{\beta_{i+\frac12}E_i^+(U_{i+1}-U_i)-\beta_{i-\frac12}E_i^-(U_i-U_{i-1})}{h^2}
\end{equation}
of $(\beta u')'-cu'$ at $x_i$, where $U_i$ is the approximation of $u(x_i)$, $\beta_{i\pm1/2}=\beta(x_{i\pm1/2})$ and
\begin{equation}\label{eq:E}
 E_i^+=\frac{e^{-\lambda_i^+}}{s_i},\quad E_i^-=\frac{e^{\lambda_i^-}}{s_i},\quad
 \lambda_i^+=\int_{x_i}^{x_{i+1/2}}\frac c\beta\dd x,\quad
 \lambda_i^-=\int_{x_{i-1/2}}^{x_i}\frac c\beta\dd x .
\end{equation}
Here $s_i$ is the cell average of $Q/Q(x_i)$. Replacing $c/\beta$ by its average on each half cell yields
\begin{equation}\label{eq:s}
 s_i=\half\bigl(\varphi(\lambda_i^+)+\varphi(-\lambda_i^-)\bigr),\qquad
 \varphi(z)=\int_0^1e^{-zt}\dd t=\frac{1-e^{-z}}z ,
\end{equation}
so that only the half-cell integrals $\lambda_i^\pm$ are required. Since $s_i\ge\frac12\varphi(-\lambda_i^-)$, the factors $E_i^\pm$ satisfy
\begin{equation}\label{eq:Ebound}
 0<E_i^-\le\frac{2\lambda_i^-}{1-e^{-\lambda_i^-}}\le2(1+\abs{\lambda_i^-}),
\end{equation}
with an analogous bound for $E_i^+$. Consequently, the weights in \eqref{eq:scheme} remain bounded even for small $\beta$, provided that the ratio of the maximum to the minimum value of $\beta$ within a cell is bounded.
When $\beta$ and $c\ne0$ are constant and $p=ch/(2\beta)$, we have $\lambda_i^\pm=p$, $s_i=\sinh p/p$, and
$E_i^\pm=pe^{\mp p}/\sinh p$, so \eqref{eq:scheme} reduces to
\begin{equation}\label{eq:ias}
 (D_hU)_i=\beta p\coth p\,\frac{U_{i+1}-2U_i+U_{i-1}}{h^2}-c\,\frac{U_{i+1}-U_{i-1}}{2h} ,
\end{equation}
which is the classical exponentially fitted scheme of Allen and Southwell \cite{AllenSouthwell1955} and Il'in \cite{Ilin1969}, exact for
$1$, $x$, and $e^{cx/\beta}$. Relative to central differences, it introduces numerical diffusion
$\beta(p\coth p-1)$, which behaves like $c^2h^2/(12\beta)$ for small $\abs p$ and approaches first-order
upwind differencing as $\abs p\to\infty$.

Along the vertical grid lines $x=x_i$ we apply the same construction with $c_2$. Let $E_{il}^{1,\pm}$ denote the factors
\eqref{eq:E} computed from $c_1/\beta$ along $y=y_l$, and let $E_{il}^{2,\pm}$ denote those computed from $c_2/\beta$ along $x=x_i$, each using its own cell average $s$. The
difference equation at a regular point $(x_i,y_l)$ is then
\begin{equation}\label{eq:scheme2d}
\begin{aligned}
 &\frac{\beta_{i+\frac12,l}E_{il}^{1,+}(U_{i+1,l}-U_{il})-\beta_{i-\frac12,l}E_{il}^{1,-}(U_{il}-U_{i-1,l})}{h^2}\\
 &\quad+\frac{\beta_{i,l+\frac12}E_{il}^{2,+}(U_{i,l+1}-U_{il})-\beta_{i,l-\frac12}E_{il}^{2,-}(U_{il}-U_{i,l-1})}{h^2}
 -\sigma_{il}U_{il}=f_{il} .
\end{aligned}
\end{equation}
Notice that no single integrating factor for both directions is required; a scalar function $Q$ satisfying
$\nabla Q=-Q\bc/\beta$ exists only when $\bc/\beta$ is a gradient field.

\begin{remark}\label{rem:normalization}
Normalizing by the point value $Q(x_i)$ rather than the cell average of $Q$ corresponds to setting $s_i=1$. While the two choices differ only by $O(h^2)$ for fixed coefficients, the difference becomes substantial at large mesh P\'eclet numbers. For constant coefficients, setting $s_i=1$ multiplies the $x$- and $y$-difference terms in \eqref{eq:scheme2d} by $\sinh p_1/p_1$ and $\sinh p_2/p_2$, respectively, where $p_k=c_kh/(2\beta)$; these factors grow exponentially with $\abs{p_k}$ while $\sigma$ and $f$ remain unscaled (see Example~\ref{ex:layer2d}).
\end{remark}

\subsection{Interface relations}\label{sec:rel2d}

\begin{figure}[htb]
\centering
\includegraphics[width=0.56\textwidth]{figures/geometry.pdf}
\caption{Regular points (dots) and irregular points (circles), the point $\bX^*$ closest to an irregular
point $P$, the local coordinates, and the block of grid points used at $P$.}\label{fig:geometry}
\end{figure}

Let $P$ be an irregular point and $\bX^*\in\Gamma$ the point of $\Gamma$ closest to
$P$; see Figure~\ref{fig:geometry}. We assume that $h$ is so small that $\bX^*$ is unique and that the block of the nine
grid points around $P$ lies in $\overline\Omega$. We use the local coordinates $\xi=(\bx-\bX^*)\cdot\bn$ and
$\eta=(\bx-\bX^*)\cdot\bt$, where $\bn=(n_1,n_2)$ is the normal at $\bX^*$ and
$\bt=(-n_2,n_1)$. Near $\bX^*$ the interface is the graph
$\xi=\chi(\eta)$ with $\chi(0)=\chi'(0)=0$. We write $\chi''$ for $\chi''(0)$; for a
circle of radius $r$ with outward normal, $\chi''=-1/r$. Primes on $w$ and $v$
denote derivatives with respect to the arc length in the direction of $\bt$. Let $\rho=\beta^-/\beta^+$,
$\mu_1^\pm=\beta_\xi^\pm-c_\xi^\pm$ and $\mu_2^\pm=\beta_\eta^\pm-c_\eta^\pm$, where
$c_\xi=\bc\cdot\bn$ and $c_\eta=\bc\cdot\bt$. All quantities are evaluated at $\bX^*$.

\begin{lemma}\label{lem:rel2d}
Let $\Gamma\in C^2$, $w\in C^2(\Gamma)$, $v\in C^1(\Gamma)$, and let $u$ be a
solution of \eqref{eq:2d}, \eqref{eq:jumps} that is $C^2$ up to $\Gamma$ on each side.
Then
\begin{equation}\label{eq:rel2d}
\begin{aligned}
 u^+&=u^-+w,\qquad u_\eta^+=u_\eta^-+w',\qquad u_\xi^+=\rho u_\xi^-+\frac v{\beta^+},\\
 u_{\eta\eta}^+&=u_{\eta\eta}^--\chi''(u_\xi^+-u_\xi^-)+w'',\\
 u_{\xi\eta}^+&=\rho u_{\xi\eta}^-+\chi''(u_\eta^+-\rho u_\eta^-)
 +\frac{v'-\beta_\eta^+u_\xi^++\beta_\eta^-u_\xi^-}{\beta^+},\\
 u_{\xi\xi}^+&=\rho(u_{\xi\xi}^-+u_{\eta\eta}^-)-u_{\eta\eta}^+
 +\frac{\mu_1^-u_\xi^--\mu_1^+u_\xi^++\mu_2^-u_\eta^--\mu_2^+u_\eta^++\sigma^+u^+-\sigma^-u^-+\jump f}{\beta^+} .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
We differentiate $\jump u(\chi(\eta),\eta)=w$ along the interface. At $\eta=0$,
where $\chi'=0$, the first derivative gives $\jump{u_\eta}=w'$ and the second one
$\jump{u_\xi}\chi''+\jump{u_{\eta\eta}}=w''$; here derivatives with respect to $\eta$
equal derivatives with respect to the arc length up to second order. The normal
at $(\chi(\eta),\eta)$ is $(1,-\chi')/\sqrt{1+\chi'^2}$, so the flux condition is
$\jump{\beta(u_\xi-\chi'u_\eta)}=v\sqrt{1+\chi'^2}$. At $\eta=0$ this is the relation
for $u_\xi^+$, and its derivative is
$\jump{\beta_\eta u_\xi+\beta(u_{\xi\eta}-\chi''u_\eta)}=v'$, which gives the relation for
$u_{\xi\eta}^+$. The differential operator is invariant under rotations, so
$\beta(u_{\xi\xi}+u_{\eta\eta})+\mu_1u_\xi+\mu_2u_\eta-\sigma u=f$ on each side.
Subtracting the two equations gives the last relation.
\end{proof}

Let $q=(u,u_\xi,u_\eta,u_{\xi\xi},u_{\eta\eta},u_{\xi\eta})\tran$ be the vector of the
derivatives up to second order at $\bX^*$. By Lemma~\ref{lem:rel2d}, $q^+=Bq^-+b$
with a matrix $B$ and a vector $b$ that depend only on the coefficients, on
$\chi''$ and on the jump data. In the order
$(u,u_\xi,u_\eta,u_{\eta\eta},u_{\xi\eta},u_{\xi\xi})$ the matrix is lower triangular
with the diagonal entries $1,\rho,1,1,\rho,\rho$. Hence it is invertible, and
$q^-=B^{-1}q^+-B^{-1}b$.

\subsection{Irregular points}\label{sec:irr2d}

Let $P$ lie on the side $s\in\{-,+\}$, and let $\bar s$ denote the opposite side. We write
$q^{\bar s}=B_sq^s+b_s$, where $B_-=B$, $b_-=b$, $B_+=B^{-1}$, and $b_+=-B^{-1}b$. The
difference equation at $P$ uses the $3\times3$ stencil of grid points $\bx_1,\dots,\bx_9$ centered at
$P$,
\begin{equation}\label{eq:irr2d}
 \sum_{k=1}^9\gamma_kU_k-\sigma_PU_P=f_P+G_P ,
\end{equation}
where $\bx_1,\dots,\bx_4$ are the four axis-aligned neighbors of $P$, $\bx_5=P$, and $\bx_6,\dots,\bx_9$ are the
diagonal neighbors. For a stencil point with local coordinates $(\xi_k,\eta_k)$, set
$m_k=(1,\xi_k,\eta_k,\frac12\xi_k^2,\frac12\eta_k^2,\xi_k\eta_k)\tran$. Taylor expansion about $\bX^*$
gives $u(\bx_k)=m_k\cdot q^s+O(h^3)$ if $\bx_k\in\Omega^s$, and
$u(\bx_k)=m_k\cdot(B_sq^s+b_s)+O(h^3)$ otherwise. Since $P$ has local coordinates
$(\xi_P,0)$, we have $u_\xi(P)=u_\xi^s+\xi_Pu_{\xi\xi}^s+O(h^2)$ and
$u_\eta(P)=u_\eta^s+\xi_Pu_{\xi\eta}^s+O(h^2)$. Writing $\mu_1^P=(\nabla\beta-\bc)(P)\cdot\bn$ and
$\mu_2^P=(\nabla\beta-\bc)(P)\cdot\bt$, we obtain
\begin{equation}\label{eq:ellP}
 (\Lop u+\sigma u)(P)=\ell_P\cdot q^s+O(h),\quad
 \ell_P=\bigl(0,\mu_1^P,\mu_2^P,\beta(P)+\xi_P\mu_1^P,\beta(P),\xi_P\mu_2^P\bigr)\tran .
\end{equation}
Matching the terms in $q^s$ leads to the six linear conditions and correction term
\begin{equation}\label{eq:mom2d}
 \sum_{\bx_k\in\Omega^s}\gamma_km_k+\sum_{\bx_k\in\Omega^{\bar s}}\gamma_kB_s\tran m_k
 =\ell_P,\qquad
 G_P=\sum_{\bx_k\in\Omega^{\bar s}}\gamma_km_k\cdot b_s .
\end{equation}
In standard IIM formulations, the coefficients on the right-hand side are evaluated at $\bX^*$, yielding
$(0,\mu_1^s,\mu_2^s,\beta^s,\beta^s,0)\tran$ instead of $\ell_P$ \cite{LeVequeLi1994,LiIto2006}. Although both choices produce the same order of
truncation error, using $\ell_P$ allows the sign conditions below to be satisfied at all irregular points on coarser grids (see Example~\ref{ex:var2d}).

The six equations \eqref{eq:mom2d} leave three degrees of freedom among the nine weights. Following the maximum-principle-preserving IIM of Li and Ito \cite{LiIto2001}, we enforce nonnegativity at the eight neighbors of $P$ and select the solution closest to the standard five-point weights $g^0=(1,1,1,1,-4,0,0,0,0)$ by solving
\begin{equation}\label{eq:qp}
 \min\ \sum_{k=1}^9\Bigl(\frac{h^2\gamma_k}{\beta(P)}-g_k^0\Bigr)^2\quad
 \text{subject to \eqref{eq:mom2d} and }\gamma_k\ge0\text{ for }\bx_k\ne P .
\end{equation}
By Proposition~\ref{prop:solv} below, \eqref{eq:qp} is feasible whenever $h$ is sufficiently small.

On coarser grids, however, \eqref{eq:qp} may be infeasible, especially when the mesh P\'eclet number
$h\abs\bc/\beta$ is large. In that case we introduce local numerical diffusion at $P$ by deriving the stencil in the same manner for the modified equation
\begin{equation}\label{eq:numdiff}
 (1+\kappa_P)\nabla\cdot(\beta\nabla u)-\bc\cdot\nabla u-\sigma u=f
\end{equation}
on both sides of $\Gamma$, with the same jump conditions \eqref{eq:jumps} and a parameter $\kappa_P>0$. In the implementation, $\bc$,
$\sigma$, and $f$ are replaced by $\bc/(1+\kappa_P)$, $\sigma/(1+\kappa_P)$, and $f/(1+\kappa_P)$ in \eqref{eq:rel2d},
\eqref{eq:irr2d}, and \eqref{eq:ellP}, and the resulting discrete equation is multiplied by $1+\kappa_P$, which alters the truncation error by
$O(\kappa_P)$. Call $\kappa_P$ admissible if \eqref{eq:qp} has a feasible point. We test $1+\kappa_P=2,4,8,\dots$ until an admissible value
is found, and then refine $1+\kappa_P$ by bisection between the last two values to within $1\,\%$ relative accuracy. Because the set of admissible values
need not be an interval, the value returned can exceed the smallest admissible one. By Proposition~\ref{prop:solv}, $\kappa_P=0$ for sufficiently small $h$, and by
Remark~\ref{rem:peclet} the doubling procedure terminates for all $\bc$ and $\sigma$ whenever $h\le h_1$, where $h_1$ depends only on $\Gamma$ and $\beta$.
On coarser grids, interface curvature or variations in $\beta$ (especially at large diffusion ratios) can prevent any $\kappa_P$ from being admissible, or all admissible values may fall between consecutive tested powers of two. We therefore terminate the search if
$1+\kappa_P>10^8$, reset $\kappa_P=0$, drop the sign constraints at $P$, and
take the minimum-distance solution of \eqref{eq:mom2d} to $g^0$. Among all results tabulated in Section~\ref{sec:num}, this fallback occurs only
in Example~\ref{ex:contrast} at $N=20$.

\subsection{Algorithm and implementation details}\label{sec:algorithm}

The overall procedure is summarized in Algorithm~\ref{alg:main}, followed by several remarks on its implementation.

\begin{FloatAlgo}{Integrating factor immersed interface method.}\label{alg:main}
\begin{enumerate}
\item Determine the subdomain ($\Omega^-$ or $\Omega^+$) containing each grid point, and classify each interior grid point as regular or irregular according to whether any segment to its four neighbors intersects the opposite subdomain.
\item \emph{Regular points.} Evaluate the half-cell integrals of $c_1/\beta$ and $c_2/\beta$ by quadrature, compute $E^{1,\pm}$ and $E^{2,\pm}$ from \eqref{eq:E}--\eqref{eq:s}, and assemble \eqref{eq:scheme2d}.
\item \emph{Irregular points.} For each irregular point $P$:
\begin{enumerate}
\item Locate the closest point $\bX^*\in\Gamma$ and compute $\bn$, $\bt$, and $\chi''$.
\item Evaluate $\beta$, $\bc$, $\sigma$, $\nabla\beta$, and $f$ at $P$ and from both sides at $\bX^*$, along with $w,w',w'',v,v'$ at $\bX^*$. Form
$\ell_P$ from \eqref{eq:ellP}, $B$ and $b$ from \eqref{eq:rel2d}, and $B_s$, $b_s$.
\item Set $\kappa_P=0$ and solve \eqref{eq:qp}.
\item If \eqref{eq:qp} is infeasible, apply \eqref{eq:numdiff} by doubling $1+\kappa_P$ until a feasible point is found or $1+\kappa_P>10^8$. If a feasible point is found, refine $1+\kappa_P$ by bisection between the last two values; otherwise reset $\kappa_P=0$ and drop the sign conditions.
\item Compute $G_P$ from \eqref{eq:mom2d} and assemble \eqref{eq:irr2d}.
\end{enumerate}
\item Move the boundary values to the right-hand side and solve the resulting linear system.
\end{enumerate}
\end{FloatAlgo}

For the half-cell integrals $\lambda^\pm$, any quadrature rule with $O(h^3)$ error (such as the
trapezoidal rule on each half cell) preserves second-order accuracy by Lemma~\ref{lem:truncreg}, while the sign structure of the regular-point matrix holds for arbitrary approximations. When $\abs{\lambda^\pm}$ is large, both the numerator and the denominator in \eqref{eq:E} can overflow in floating-point arithmetic; rewriting \eqref{eq:E} in the equivalent form
\begin{equation*}
 E^+=\frac2{\varphi(-\lambda^+)+e^{\lambda^+}\varphi(-\lambda^-)},\qquad
 E^-=\frac2{\varphi(\lambda^-)+e^{-\lambda^-}\varphi(\lambda^+)}
\end{equation*}
avoids overflow whenever $\lambda^+$ and $\lambda^-$ have the same sign.

To find the projection $\bX^*$, an explicit formula is available for a circle. For a general parametrized curve $\bX(\vartheta)$, we solve
$(\bX(\vartheta)-P)\cdot\bX'(\vartheta)=0$ by Newton's method, initialized from the closest of a set of sample points along $\Gamma$. Arc-length
derivatives of $w$ and $v$ follow from their derivatives with respect to $\vartheta$, and for a
counterclockwise parametrization $-\chi''$ is the curvature of $\Gamma$ at $\bX^*$.

To solve the least-distance problem \eqref{eq:qp}, we scale \eqref{eq:mom2d} as in the proof of Proposition~\ref{prop:solv} and
eliminate the equality constraints using an orthonormal basis for the null space of the $6\times9$ constraint matrix. This reduces \eqref{eq:qp} to a problem with
three unknowns and eight linear inequalities, which we solve using the nonnegative least squares algorithm of Lawson and Hanson
\cite{LawsonHanson1995}; the same algorithm detects infeasibility directly.

Regarding computational cost, since there are $O(1/h)$ irregular points among $O(1/h^2)$ unknowns, assembling the irregular-point stencils accounts for only a small fraction of the total work on fine grids. Each row of the matrix has at most nine nonzero entries, and the stencil weights depend only on the coefficients and $\Gamma$. Thus, if only $f$, $w$, $v$, or $u_D$ change---as in an implicit time-stepping scheme with fixed step size and a stationary interface---both the stencil weights and the matrix factorization can be reused.

\section{Analysis}\label{sec:analysis}

We write the method as $AU=F$, where $U$ contains the values at the interior grid points and the boundary values have been moved to the right-hand side.
Inequalities between matrices and vectors are meant entrywise. A Z-matrix is a square matrix with nonpositive off-diagonal entries.

\subsection{The scheme without an interface}\label{sec:stab}

The following lemma is standard \cite{BermanPlemmons1994,Varga2000}; we include the short proof.

\begin{lemma}\label{lem:mmatrix}
Let $B$ be an irreducible Z-matrix with nonnegative row sums, at least one of which
is positive. Then $B$ is nonsingular and $B^{-1}\ge0$, that is, $B$ is a nonsingular
M-matrix.
\end{lemma}

\begin{proof}
Let $Bx\ge0$ and suppose that $m=\min_ix_i<0$ is attained at $i_0$. Then
$0\le(Bx)_{i_0}\le m\sum_kb_{i_0k}\le0$, so $x_k=m$ whenever $b_{i_0k}\ne0$. By
irreducibility $x_k=m$ for all $k$, which contradicts $Bx\ge0$ in a row with positive row
sum. Hence $Bx\ge0$ implies $x\ge0$, which gives both claims.
\end{proof}

\begin{lemma}\label{lem:truncreg}
Let $\beta\in C^3$, $c\in C^2$ and $u\in C^4$ on the interval $[x_{i-1},x_{i+1}]$ of a grid line. Then
\begin{equation*}
 (D_hu)(x_i)=\bigl((\beta u')'-cu'\bigr)(x_i)+O(h^2),
\end{equation*}
and the constant depends only on $\beta_{\min}$ and on bounds for $\beta$, $c$, $u$ and their derivatives. This remains true if the integrals
$\lambda_i^\pm$ are replaced by quadrature rules with errors $O(h^3)$, for example the trapezoidal rule on each half cell.
\end{lemma}

\begin{proof}
Let $q(s)=\beta(x_i+s)\exp\bigl(-\int_{x_i}^{x_i+s}c/\beta\dd x\bigr)$. Then
$s_i(D_hu)(x_i)=R_i$ with
\begin{equation*}
 R_i=\frac{q(\frac h2)\bigl(u(x_{i+1})-u(x_i)\bigr)-q(-\frac h2)\bigl(u(x_i)-u(x_{i-1})\bigr)}{h^2},
\end{equation*}
and Taylor expansion about $x_i$ gives
\begin{equation*}
 R_i=q'(0)u'(x_i)+q(0)u''(x_i)+O(h^2)=\bigl((\beta u')'-cu'\bigr)(x_i)+O(h^2),
\end{equation*}
because $q(0)=\beta(x_i)$ and $q'(0)=\beta'(x_i)-c(x_i)$. Next,
$\lambda_i^\pm=O(h)$ and $\lambda_i^+-\lambda_i^-=O(h^2)$, since $c/\beta\in C^1$. With
$\varphi(z)=1-\frac z2+O(z^2)$ we get
$s_i=1-\frac14(\lambda_i^+-\lambda_i^-)+O(h^2)=1+O(h^2)$. This proves the first claim. A change of $\lambda_i^\pm$ by $O(h^3)$
changes $s_i$ by $O(h^3)$ and $R_i$ by $O(h^2)$, since $u(x_{i\pm1})-u(x_i)=O(h)$.
\end{proof}

\begin{theorem}\label{thm:reg2d}
Suppose that there is no interface.
\begin{itemize}
\item[(a)] For every $h$, and for arbitrary real approximations of the half-cell integrals, the matrix $-A$ of
\eqref{eq:scheme2d} is a nonsingular M-matrix. If $f=0$, then
$\min\{0,\min u_D\}\le U_{il}\le\max\{0,\max u_D\}$ for all $i$ and $l$.
\item[(b)] If $\beta\in C^3(\overline\Omega)$, $c_1,c_2\in C^2(\overline\Omega)$,
$\sigma\in C(\overline\Omega)$ and $u\in C^4(\overline\Omega)$, and if the half-cell integrals are exact or approximated with errors
$O(h^3)$, then the truncation error is $O(h^2)$, and there are $h_0>0$ and $C$ such that $\max_{i,l}\abs{U_{il}-u(x_i,y_l)}\le Ch^2$ for
$h\le h_0$.
\end{itemize}
\end{theorem}

\begin{proof}
(a) The weights of the four neighbors in \eqref{eq:scheme2d} are positive. The row sums of $-A$ are $\sigma_{il}\ge0$, and in the rows
corresponding to grid points adjacent to $\partial\Omega$ a positive boundary weight is added because the boundary values were moved to the right-hand side. Since $-A$ is irreducible, Lemma~\ref{lem:mmatrix} implies that $-A$ is a nonsingular M-matrix. Let $L_hU$ denote the left-hand side of \eqref{eq:scheme2d}. If
$f=0$ and $m=\max\{0,\max u_D\}$, then $V=U-m$ satisfies $(L_hV)_{il}=\sigma_{il}m\ge0$ at interior grid points and $V\le0$ on
$\partial\Omega$. Hence $-AV\le0$, so $V\le0$; the lower bound follows analogously.

(b) Applying Lemma~\ref{lem:truncreg} to $x\mapsto u(x,y_l)$ and $y\mapsto u(x_i,y)$ shows that
the two directional parts of \eqref{eq:scheme2d} approximate $(\beta u_x)_x-c_1u_x$ and
$(\beta u_y)_y-c_2u_y$ with $O(h^2)$ truncation error. For convergence, choose $\kappa>0$ such that
$\beta_{\min}\kappa^2-\kappa\max\abs{\beta_x-c_1}\ge2$ and set
$\phi=e^{\kappa(b-a)}-e^{\kappa(x-a)}\ge0$. Then
\begin{equation*}
 -\Lop\phi=e^{\kappa(x-a)}\bigl(\beta\kappa^2+(\beta_x-c_1)\kappa\bigr)+\sigma\phi\ge2,
\end{equation*}
so $-L_h\phi\ge1$ at all interior grid points for $h\le h_0$. Let $e=U-u$ and
$R=\max\abs{L_he}=O(h^2)$. Because $R\phi\pm e\ge0$ on $\partial\Omega$ and
$-L_h(R\phi\pm e)\ge0$ in $\Omega$, part (a) yields $R\phi\pm e\ge0$, i.e., $\abs e\le R\phi$.
\end{proof}

When $f=0$, the numerical solution satisfies the discrete maximum principle in (a) for every mesh P\'eclet number, whereas the error constant in
(b) depends on $\beta_{\min}$.

\subsection{The truncation error at the irregular points}\label{sec:trunc}

\begin{lemma}\label{lem:trunc2d}
Let $\Gamma\in C^2$, let the restrictions of $u$ to $\Omega^-$ and $\Omega^+$ extend to $C^3$ functions
in a neighborhood of $\Gamma$, let $\beta$ be $C^1$ and $\bc$, $\sigma$, $f$ be continuous on each closed side,
and assume $h^2\abs{\gamma_k}\le K$ for all $k$. Then the truncation error
of \eqref{eq:irr2d} with $\kappa_P=0$ is bounded by $Ch$, where $C$ depends on $K$ but not on $h$ or on
the position of $P$ relative to $\Gamma$.
\end{lemma}

\begin{proof}
The Taylor remainders at the points $\bx_k$ are $O(h^3)$, since $\abs{\xi_k},\abs{\eta_k}\le2\sqrt2h$. By
\eqref{eq:mom2d}, $\sum\gamma_ku(\bx_k)-G_P=\ell_P\cdot q^s+O(h)$. By \eqref{eq:ellP} this is
$(\Lop u+\sigma u)(P)+O(h)=f_P+\sigma_Pu(P)+O(h)$.
\end{proof}

\subsection{Solvability of the least-distance problem}\label{sec:solv}

\begin{proposition}\label{prop:solv}
Let $\Gamma$ be a closed $C^2$ curve, let $\beta$ be $C^1$ and $\bc$, $\sigma$ continuous on each
closed side. There are constants $h_1>0$ and $K$ such that for $h\le h_1$ problem \eqref{eq:qp} has a feasible point at every
irregular point $P$, and its solution satisfies
\begin{equation}\label{eq:signs}
 \gamma_k\ge0\ \text{ for }\bx_k\ne P,\qquad h^2\abs{\gamma_k}\le K\ \text{ for }1\le k\le9 .
\end{equation}
The constants depend on $\Gamma$, on $\beta$ and on upper bounds for $\abs\bc$ and $\sigma$, but not on $h$ and not on the
position of $\Gamma$ relative to the grid.
\end{proposition}

\begin{proof}
Let $g_k=h^2\gamma_k/\beta(P)$. We multiply the six equations in \eqref{eq:mom2d} by $h^2/\beta(P)$ and then by
$1,h^{-1},h^{-1},h^{-2},h^{-2},h^{-2}$. The result is a linear system $\hat Mg=\hat b$ with
$\hat b=(0,0,0,1,1,0)\tran+O(h)$, because $\abs{\xi_P}\le h$. We compare it with the system for a straight
interface, for coefficients that are constant on each side, and for $\bc=0$, $\sigma=0$. By
Lemma~\ref{lem:rel2d}, the additional entries of $B_s$ appear in $\hat M$ with a factor $h$ or $h^2$. A grid
point of the block that lies between $\Gamma$ and its tangent at $\bX^*$ has the normal coordinate $O(h^2)$, and
for points on a straight interface it does not matter to which side they are assigned. Hence, uniformly with respect to $P$,
$\hat M=M_*(\bn,d,\rho)+O(h)$,
where $M_*(\bn,d,\rho)$ is the matrix for the straight interface, $d=\abs{P-\bX^*}/h$,
$\rho=\beta^s/\beta^{\bar s}$ at $\bX^*$, and the normal $\bn$ points from the side of $P$ to the other side. For $P\in\Omega^+$ this is
the opposite of the normal in Section~\ref{sec:rel2d}. Then $\bn$ and $\bt$, and with them the coordinates $\xi$ and $\eta$, change
their signs, and the second and third equations of $\hat Mg=\hat b$ are multiplied by $-1$ before the comparison, which does not
change the solutions. Since the
segment from $P$ to a neighbor contains a point of $\Gamma$, $d\le\max\{\abs{n_1},\abs{n_2}\}+O(h)$. A change of $d$ by
$O(h)$ changes $M_*$ by $O(h)$, so we may assume $d\le\max\{\abs{n_1},\abs{n_2}\}$. The set of all
$(\bn,d,\rho)$ with $\abs\bn=1$, $0\le d\le\max\{\abs{n_1},\abs{n_2}\}$ and $\rho$ between the minimum and
the maximum of $\beta^\pm/\beta^\mp$ on $\Gamma$ is compact, and $M_*$ is continuous. By Lemma~\ref{lem:flat}, for every
element of this set $M_*$ has rank six and the limit system has a solution $g$ with $g_k>0$ for $\bx_k\ne P$. A system
with a matrix $M$ and a right-hand side $r$ close to those of the limit system has the solution
$g+M\tran(MM\tran)^{-1}(r-Mg)$, which is close to $g$. By compactness there are constants $m_0>0$ and $C_0$ such that for
$h\le h_1$ the system $\hat Mg=\hat b$ has at every irregular point a solution $g'$ with $g'_k\ge m_0$ for
$\bx_k\ne P$ and $\abs{g'}\le C_0$. So \eqref{eq:qp} has a feasible point, and its solution satisfies
$\abs{g-g^0}\le\abs{g'-g^0}$.
\end{proof}

\begin{remark}\label{rem:peclet}
In $\hat M$ and $\hat b$ the functions $\bc$ and $\sigma$ occur only in the products $h\bc/\beta$ and $h^2\sigma/\beta$,
and they occur linearly. Let $p_\Gamma$ be the maximum of $h\abs\bc/\beta$ and $h^2\sigma/\beta$ near $\Gamma$ on both sides.
With the numerical diffusion \eqref{eq:numdiff}, $\hat M$ and $\hat b$ differ from their limits by at most
$C\bigl(h+p_\Gamma/(1+\kappa_P)\bigr)$, where $C$ depends only on $\Gamma$ and $\beta$. By the proof of
Proposition~\ref{prop:solv} there are $h_1>0$ and $C_1$, depending only on $\Gamma$ and $\beta$, such that for $h\le h_1$ and
for all $\bc$ and $\sigma$ problem \eqref{eq:qp} is solvable if $1+\kappa_P\ge\max\{1,C_1p_\Gamma\}$. So a large mesh P\'eclet
number is not an obstacle for the sign conditions if $h\le h_1$, and the numerical diffusion $\kappa_P\beta$ that is needed is at most of the
order $h\abs\bc+h^2\sigma$; the first term is the order of the numerical diffusion of upwind differences. For $\kappa_P>0$ the off-diagonal entries of
$-A$ are nonpositive by construction. That $-A$ is then an M-matrix is checked numerically in Section~\ref{sec:num}.
\end{remark}

\subsection{Convergence}\label{sec:conv2d}

The truncation error is only of first order at the $O(1/h)$ irregular points. We therefore need a bound for the discrete Green function, that is,
for the entries of $(-A)^{-1}$, summed over these points, and obtain it with a comparison function. Li and Ito \cite{LiIto2001} also
used comparison functions, but needed a condition on the position of $\Gamma$ relative to the grid; see the discussion in
\cite{BealeLayton2006}. We use a function that is quadratic in the distance to $\Gamma$ in a strip of width $O(h)$. For this function
the left-hand sides of the irregular equations follow from the conditions \eqref{eq:mom2d} alone, so that no condition on the position of
$\Gamma$ is needed.

We also introduce an auxiliary function $\phi$. Let $\Omega'$ be a disk containing $\overline\Omega$, and extend $\beta>0$ and
$\bc$ from $\Omega^+$ to $C^3$ functions on $\Omega'\setminus\Omega^-$. Choose a smooth cutoff function $\zeta$ with compact support in
$\Omega$ satisfying $0\le\zeta\le1$ and $\zeta=1$ in a neighborhood of $\Omega^-\cup\Gamma$, and let $\phi$ solve
\begin{equation}\label{eq:aux}
\begin{aligned}
 -\nabla\cdot(\beta\nabla\phi)+\bc\cdot\nabla\phi+\zeta\sigma\phi&=2&&\text{in }\Omega'\setminus\Gamma,\\
 \jump\phi=0,\quad\jump{\beta\,\partial_{\bn}\phi}&=0&&\text{on }\Gamma,\qquad \phi=0\ \text{ on }\partial\Omega' .
\end{aligned}
\end{equation}
By the maximum principle \cite[Chapter~8]{GilbargTrudinger2001} $\phi$ is positive in $\Omega'$, and for smooth $\Gamma$ and
coefficients it is smooth on each closed side \cite{LRU1966}. In $\Omega$ we have
$-\Lop\phi=2+(1-\zeta)\sigma\phi\ge2$, with equality near $\Gamma$.

\begin{theorem}\label{thm:conv2d}
Let $\Gamma\subset\Omega$ be a closed $C^4$ curve, let the coefficients be $C^3$ on each closed side, let $u$ be $C^4$ on each closed side, and assume that $\phi$ is $C^4$ on each closed side for some choice of $\Omega'$, $\zeta$ and the extensions. Let the half-cell integrals be exact or approximated with
errors $O(h^3)$. There are constants $h_0>0$ and $C$, independent of $h$ and of the position
of $\Gamma$ relative to the grid, such that for $h\le h_0$ problem \eqref{eq:qp} is solvable at every irregular point, so that
$\kappa_P=0$, the matrix
$-A$ is a nonsingular M-matrix and
\begin{equation*}
 \max_P\abs{U_P-u(P)}\le Ch^2 .
\end{equation*}
\end{theorem}

\begin{proof}
Let $h\le h_1$, so that \eqref{eq:signs} holds at the irregular points. Let $\mathcal B=-A$, and for a grid function $\psi$ let
$(L_h\psi)(P)$ be the left-hand side of the equation at $P$, including the boundary points. If $\psi\ge0$ on
$\partial\Omega$, then $(\mathcal B\psi)_P\ge-(L_h\psi)(P)$, because the weights of the boundary points are nonnegative. In the
following, $C$ denotes constants independent of $h$, $P$ and the position of $\Gamma$.

\emph{Step 1: M-matrix.} At regular points $-(L_h\phi)(P)\ge2-Ch^2$ by Lemma~\ref{lem:truncreg}. At irregular points $\phi$
satisfies \eqref{eq:rel2d} with $w=v=\jump f=0$, so $G_P=0$ for $\phi$, and $-(L_h\phi)(P)\ge2-Ch$ by
Lemma~\ref{lem:trunc2d}. Hence $-L_h\phi\ge1$ at all points and $\mathcal B\phi\ge1$ for small $h$. The weights in \eqref{eq:scheme2d} are
positive, so by \eqref{eq:signs} the off-diagonal entries of $\mathcal B$ are nonpositive. A matrix with this property is a nonsingular M-matrix if there is a positive vector $x$ with
$\mathcal Bx>0$ \cite[Chapter~6]{BermanPlemmons1994}. So $\mathcal B^{-1}\ge0$, and
$\mathcal B^{-1}\mathbf 1\le\phi$, where $\mathbf 1$ is the vector with all entries equal to one.

\emph{Step 2: the sum over the irregular points.} Let $z$ be the signed distance to $\Gamma$, positive in $\Omega^+$. It is
$C^4$ for $\abs z<2r_0$ with some $r_0>0$. Let $H\in C^2[0,\infty)$ be nondecreasing with $H(\varsigma)=\varsigma$ for
$\varsigma\le r_0/2$ and $H$ constant for $\varsigma\ge r_0$. For $6h\le r_0$ let
\begin{equation*}
 F(z)=\begin{cases}\frac12z^2,&\abs z\le3h,\\[2pt] 3hH(\abs z)-\frac92h^2,&\abs z>3h,\end{cases}\qquad
 \Theta=-\frac{F(z)}{h\beta^\pm}\ \text{ in }\Omega^\pm .
\end{equation*}
The function $F$ is continuously differentiable, $\abs F+\abs{F'}\le Ch$, and $F''\ge-Ch$ except at $\abs z=3h$. Hence
$-C\le\Theta\le0$ and $\abs{\nabla\Theta}\le C$. Along a grid line on one side of $\Gamma$ the second derivative of $\Theta$ is
$-F''(z)(\partial z)^2/(h\beta)+O(1)\le C$, where $\partial z$ is the derivative of $z$ along the line. So the second differences of $\Theta$, divided by $h^2$, are bounded from
above. The factors of the differences in \eqref{eq:scheme2d} are $\beta(P)+O(h)$, and therefore
\begin{equation}\label{eq:thetareg}
 (L_h\Theta)(P)\le C\qquad\text{at all regular points.}
\end{equation}

Let $P$ be an irregular point. For the nine points of its block $\abs z\le(1+\sqrt2)h<3h$, so there
$\Theta=-z^2/(2h\beta^\pm)$. On $\Gamma$ we have $\Theta=0$, $\nabla\Theta=0$, and the matrix of the second derivatives is
$-\bn\bn\tran/(h\beta^\pm)$. It follows that $\jump\Theta=\jump{\beta\,\partial_{\bn}\Theta}=0$ and that the limits of $\Lop\Theta$ on $\Gamma$ from both
sides are $-1/h$. Hence $\Theta$ satisfies \eqref{eq:rel2d} with $w=v=\jump f=0$, so $G_P=0$ for $\Theta$. The third derivatives of $\Theta$ near $\Gamma$ are $O(1/h)$. The only nonzero component of $q^s$ is the second
derivative with respect to $\xi$. By \eqref{eq:mom2d} and \eqref{eq:signs},
\begin{equation}\label{eq:thetairr}
 (L_h\Theta)(P)=-\frac{\beta(P)+\xi_P\mu_1^P}{h\beta^s}+O\Bigl(\sum_{k=1}^9\abs{\gamma_k}\,\frac{h^3}h\Bigr)+O(h)\le-\frac1h+C .
\end{equation}
Choose $M$ larger than the constants $C$ in \eqref{eq:thetareg} and \eqref{eq:thetairr} and large enough that $\Theta+M\phi\ge0$ in
$\overline\Omega$, and let $\Psi=h(\Theta+M\phi)$. By Step~1, $-(L_h\Psi)(P)\ge0$ at the regular points and
$-(L_h\Psi)(P)\ge1$ at the irregular points. Let $\mathbf 1_I$ be the indicator vector of the set $I$ of the irregular
points. Then $\mathcal B\Psi\ge\mathbf 1_I$, and since $\Theta\le0$,
\begin{equation}\label{eq:band}
 \mathcal B^{-1}\mathbf 1_I\le\Psi\le Mh\max\phi .
\end{equation}

\emph{Step 3: convergence.} The error $e=U-u$ satisfies $\mathcal Be=\tau$ with $\abs{\tau_P}\le Ch^2$ at regular and
$\abs{\tau_P}\le Ch$ at irregular points. By Steps 1 and 2,
$\abs e\le Ch^2\,\mathcal B^{-1}\mathbf 1+Ch\,\mathcal B^{-1}\mathbf 1_I\le Ch^2$.
\end{proof}

Thus the first-order truncation errors at the irregular points contribute only
$O(h^2)$ to the global error, because the sum of the discrete Green function over these points is $O(h)$. At the regular points the
proof uses only the signs of the weights, the form $\beta(P)+O(h)$ of the factors and the order of the truncation error. So it
also covers central differences at the regular points if $h$ is small. The advantage of the integrating factor is that the
signs hold for every $h$; see Example~\ref{ex:layer2d}.

\section{Numerical examples}\label{sec:num}

In all examples below, $\Omega=(-1,1)^2$ is partitioned into $N$ cells in each direction with mesh size $h=2/N$. We prescribe an exact solution $u$ and compute the source term, boundary data, and interface jumps accordingly. Let $E_N$ denote the maximum grid error, with observed convergence order $\log_2(E_{N/2}/E_N)$. The half-cell integrals are evaluated via Gauss quadrature to machine precision, and the discrete linear systems are solved by sparse LU factorization.

Because the error varies with the placement of the interface relative to the grid, we shift $\Gamma$ by $(\frac15m_1h,\frac15m_2h)$ for $m_1,m_2\in\{0,\dots,4\}$ and report $E_N$ as the maximum over all 25 positions. Across these shifts, the ratio of the largest to the smallest error reaches 5.3 in Example~\ref{ex:contrast} and at most 1.8 in the remaining examples.

\begin{example}\label{ex:contrast}
\emph{Large diffusion contrast.} Let $\Gamma$ be the circle of radius $\frac12$
centered at $(\frac15m_1h,\,\frac15m_2h)$, with $\bc=0$ and
\begin{equation*}
\begin{aligned}
 &\beta=1,\quad \sigma=1+y^2,\quad u=e^x\cos y&&\text{in }\Omega^-,\\
 &\beta=\beta^+,\quad \sigma=1+x^2,\quad u=e^x\sin y&&\text{in }\Omega^+,
\end{aligned}
\end{equation*}
for $\beta^+=10^{-3}$, $10$, and $10^3$ (the case $\beta^+=10$, $m_1=m_2=0$ appears in \cite{Bi2020}). When $m_1=m_2=0$, twelve grid points fall directly on $\Gamma$ and are assigned to $\Omega^-$ using a small tolerance. As seen in Table~\ref{tab:ex4}, the method achieves second-order accuracy for all three contrasts without invoking numerical diffusion. For $\beta^+=10^{-3}$ at $N=20$, the sign conditions cannot be satisfied for any $\kappa_P$ at 16 of the 1420 irregular points, so they are relaxed at those points; in every other case, $-A$ is an M-matrix.

For $\beta^+=10^{-3}$, similar infeasible points also appear at a few other circle positions for $N=40$ and $N=80$, but disappear for $N=160$ and $N=320$. These points lie in $\Omega^-$ close to $\Gamma$ and stem from the high diffusion contrast: for a straight interface in the worst-case placement, every solution of \eqref{eq:mom2d} satisfies $h^2\gamma_k/\beta(P)\le0.33\,\beta^+/\beta^-$ at one or more of the eight neighbors of $P$, and on coarser grids the curvature perturbation exceeds this margin.
\end{example}

\begin{table}[htb]
\centering\small
\caption{Example~\ref{ex:contrast}. Maximum errors over 25 positions of the interface.}\label{tab:ex4}
\smallskip
\begin{tabular}{rcccccc}
\toprule
& \multicolumn{2}{c}{$\beta^+=10^{-3}$} & \multicolumn{2}{c}{$\beta^+=10$} & \multicolumn{2}{c}{$\beta^+=10^3$} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
$N$ & $E_N$ & order & $E_N$ & order & $E_N$ & order \\
\midrule
20 & 2.74\,e$-$3 &  & 5.96\,e$-$4 &  & 8.53\,e$-$4 &  \\
40 & 6.16\,e$-$4 & 2.16 & 9.32\,e$-$5 & 2.68 & 1.35\,e$-$4 & 2.66 \\
80 & 8.31\,e$-$5 & 2.89 & 2.13\,e$-$5 & 2.13 & 3.05\,e$-$5 & 2.15 \\
160 & 1.98\,e$-$5 & 2.07 & 3.73\,e$-$6 & 2.51 & 6.60\,e$-$6 & 2.21 \\
320 & 4.25\,e$-$6 & 2.22 & 8.17\,e$-$7 & 2.19 & 1.53\,e$-$6 & 2.11 \\
\bottomrule
\end{tabular}
\end{table}

\begin{example}\label{ex:var2d}
\emph{Variable coefficients and large mesh P\'eclet numbers.} Let $\Gamma$ be the circle of radius $\frac12$ centered at
$(0.1+\frac15m_1h,\,-0.05+\frac15m_2h)$, with
\begin{equation*}
\begin{aligned}
 &\beta=1+\tfrac12x^2+\tfrac13y^2,\quad \bc=k\,(2+x,\,1-\tfrac12y),\quad \sigma=1+\tfrac14xy&&\text{in }\Omega^-,\\
 &\beta=5+\sin xy,\quad \bc=k\,(1+y^2,\,2-x),\quad \sigma=2&&\text{in }\Omega^+,
\end{aligned}
\end{equation*}
and exact solution $u=e^x\cos y+xy$ in $\Omega^-$ and $u=\sin(x+2y)+x^2$ in $\Omega^+$, so that $\bc/\beta$ is not a gradient field. We test $k=1$, $10$, and $100$; at $N=20$, the mesh P\'eclet number $h\abs\bc/\beta$ in $\Omega^-$ reaches $0.24k$ near $\Gamma$.
Table~\ref{tab:ex5} confirms second-order convergence across all three regimes, with the observed order for $k=100$ rising from 1.58 to 1.93.
In every run, $-A$ is an M-matrix (its off-diagonal entries are nonpositive and the solution of $-Ax=\mathbf 1$ is strictly positive). Problem \eqref{eq:qp} is always feasible for $k=1$, while for $k=10$ local numerical diffusion is triggered only at $N=20$ (at 10\,\% of the irregular points). For $k=100$, numerical diffusion is needed for $N\le160$, with the maximum $\kappa_P$ dropping from 9.9 at $N=20$ to 0.38 at $N=160$ and vanishing everywhere at $N=320$, in agreement with Proposition~\ref{prop:solv}. At $k=100$, $N=20$, the doubling-and-bisection search of Section~\ref{sec:irr2d} returns a value of $1+\kappa_P$ between 4.4 and 10.3 times the smallest admissible value at 27 of the 1400 irregular points, and within 1\,\% in all other cases of the table; using the smallest admissible values (to 1\,\% accuracy) changes $E_N$ by at most 0.2\,\%.

Columns (a) and (b) of Table~\ref{tab:ex5} illustrate the effect of omitting the sign constraints or evaluating the right-hand side at $\bX^*$. In column (a), the sign conditions are dropped wherever \eqref{eq:qp} is infeasible; in column (b), we additionally evaluate the right-hand side of \eqref{eq:mom2d} and $\beta$ in \eqref{eq:qp} at $\bX^*$ from the side of $P$. In both variants $-A$ loses the M-matrix property, and large errors appear on coarse grids where the full scheme remains accurate (for example, version (b) produces an error of 25 at $k=10$, $N=20$). Moreover, evaluating at $\bX^*$ leaves \eqref{eq:qp} infeasible at 20\,\% of the irregular points for $k=10$, $N=20$, 6\,\% for $k=10$, $N=40$, and 12\,\% for $k=100$, $N=320$, compared with 10\,\%, 0\,\%, and 0\,\% when using $\ell_P$. On grids where \eqref{eq:qp} is feasible for both choices, neither dominates: evaluating at $\bX^*$ increases the error by a factor of 2.2 to 2.8 for $k=1$, but reduces it by a factor of 1.5 for $k=10$, $N\ge160$.

Replacing the cell-average normalization by $s=1$ (Remark~\ref{rem:normalization}) increases the errors for $m_1=m_2=0$ and $k=10$ by a factor of 5.1 to 5.7, while changing them by less than 5\,\% for $k=1$. Because the exact solution here is smooth without layers, central differencing at regular points avoids the numerical diffusion noted after \eqref{eq:ias} and yields errors 3.0 to 3.7 times smaller for $k=10$ and 5 to 32 times smaller for $k=100$; the behavior in the presence of a layer is examined in Example~\ref{ex:layer2d}.
\end{example}

\begin{table}[htb]
\centering\small
\caption{Example~\ref{ex:var2d}. Maximum errors over 25 positions of the interface. $p$: percentage of irregular points where
numerical diffusion is used. (a): sign conditions dropped where \eqref{eq:qp} is infeasible. (b): in addition, coefficients evaluated at
$\bX^*$ in \eqref{eq:mom2d} and \eqref{eq:qp}.}\label{tab:ex5}
\smallskip
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{rccccccrcc}
\toprule
& \multicolumn{2}{c}{$k=1$} & \multicolumn{2}{c}{$k=10$} & \multicolumn{5}{c}{$k=100$} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-10}
$N$ & $E_N$ & order & $E_N$ & order & $E_N$ & order & $p$ & (a) & (b) \\
\midrule
20 & 1.89\,e$-$3 &  & 2.16\,e$-$2 &  & 1.48\,e$-$1 &  & 96 & 4.02\,e$-$1 & 3.16 \\
40 & 3.35\,e$-$4 & 2.50 & 5.29\,e$-$3 & 2.03 & 4.94\,e$-$2 & 1.58 & 84 & 1.30 & 5.01 \\
80 & 7.89\,e$-$5 & 2.09 & 1.31\,e$-$3 & 2.02 & 1.58\,e$-$2 & 1.64 & 53 & 1.21\,e$-$1 & 101 \\
160 & 1.85\,e$-$5 & 2.09 & 3.21\,e$-$4 & 2.03 & 4.62\,e$-$3 & 1.78 & 23 & 4.62\,e$-$3 & 44.6 \\
320 & 4.34\,e$-$6 & 2.09 & 7.95\,e$-$5 & 2.01 & 1.22\,e$-$3 & 1.93 & 0 & 1.22\,e$-$3 & 1.17\,e$-$3 \\
\bottomrule
\end{tabular}
\end{table}

\begin{example}\label{ex:shape}
\emph{A nonconvex interface.} Using the same coefficients and exact solution as in Example~\ref{ex:var2d}, we replace $\Gamma$ by the five-lobed curve
\begin{equation*}
 r=\tfrac12+\tfrac1{10}\sin5\vartheta
\end{equation*}
in polar coordinates $(r,\vartheta)$ centered at $(0.1+\frac15m_1h,\,-0.05+\frac15m_2h)$ (Figure~\ref{fig:shape}). Its curvature ranges from $-13.1$ to $8.6$, giving a minimum radius of curvature of $0.076$. At $N=20$ this geometry is underresolved and the sign conditions fail at 4 of the 1680 irregular points for $k=1$, so Table~\ref{tab:shape} reports results for $N\ge40$, where $-A$ is an M-matrix in every case. Second-order accuracy is again observed, with the order for $k=100$ increasing from 1.59 to 1.91. Compared with the circular interface in Table~\ref{tab:ex5}, the errors lie within 10\,\% for $k=10$ and $k=100$, are 1.2 to 1.5 times larger for $k=1$, and require numerical diffusion at nearly the same fraction of irregular points.
\end{example}

\begin{figure}[htb]
\centering
\includegraphics[width=0.94\textwidth]{figures/shape.pdf}
\caption{Example~\ref{ex:shape} with $m_1=m_2=0$: (a) irregular points in $\Omega^-$ (dots) and in $\Omega^+$ (circles) for $N=40$;
(b) contour lines of the numerical solution for $k=10$, $N=80$.}\label{fig:shape}
\end{figure}

\begin{table}[htb]
\centering\small
\caption{Example~\ref{ex:shape}. Maximum errors over 25 positions of the interface. $p$: percentage of irregular points where
numerical diffusion is used (zero for $k=1$ and $k=10$).}\label{tab:shape}
\smallskip
\begin{tabular}{rccccccr}
\toprule
& \multicolumn{2}{c}{$k=1$} & \multicolumn{2}{c}{$k=10$} & \multicolumn{3}{c}{$k=100$} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-8}
$N$ & $E_N$ & order & $E_N$ & order & $E_N$ & order & $p$ \\
\midrule
40 & 5.05\,e$-$4 &  & 5.23\,e$-$3 &  & 5.07\,e$-$2 &  & 85 \\
80 & 9.70\,e$-$5 & 2.38 & 1.32\,e$-$3 & 1.99 & 1.68\,e$-$2 & 1.59 & 54 \\
160 & 2.14\,e$-$5 & 2.18 & 3.26\,e$-$4 & 2.02 & 5.00\,e$-$3 & 1.75 & 23 \\
320 & 5.13\,e$-$6 & 2.06 & 8.12\,e$-$5 & 2.01 & 1.33\,e$-$3 & 1.91 & 0 \\
\bottomrule
\end{tabular}
\end{table}

\begin{example}\label{ex:layer2d}
\emph{A boundary layer.} Let $\Gamma$ be the circle of radius $\frac12$ centered at
$(\frac15m_1h,\,\frac15m_2h)$, with $\bc=(1,0)$, $\sigma=0$, and
\begin{equation*}
\begin{aligned}
 &\beta=2,\quad u=e^x\cos y&&\text{in }\Omega^-,\\
 &\beta=\frac1{1+99x^8},\quad u=\sin(x+2y)+x^2+e^{-(1-x)-11(1-x^9)}&&\text{in }\Omega^+ .
\end{aligned}
\end{equation*}
In $\Omega^+$, the diffusion coefficient drops to $10^{-2}$ at the outflow boundary $x=1$, producing a boundary layer of width $10^{-2}$ where the exponential term satisfies the homogeneous equation. We compare four discretizations that differ solely at the regular points: the scheme \eqref{eq:scheme2d}, the unnormalized variant $s=1$ of Remark~\ref{rem:normalization}, central differencing, and first-order upwind differencing for advection. Table~\ref{tab:layer2d} reports the maximum errors over the 25 interface shifts, and Figure~\ref{fig:layer} displays the profiles near the outflow layer. No numerical diffusion is triggered at the irregular points, and the integrating factor scheme yields an M-matrix throughout. Its errors are 10 to 26 times smaller than those of central differences (which exhibit spurious oscillations until the layer is resolved) and 3 to roughly 100 times smaller than those of upwind differences, while cell-average normalization reduces the error by a factor of 2.4 to 6.2 relative to $s=1$. Full second-order accuracy is recovered once the grid resolves the layer. Because the error peaks near the outflow boundary, shifting the interface changes $E_N$ by less than 8\,\%.
\end{example}

\begin{table}[htb]
\centering\small
\caption{Example~\ref{ex:layer2d}. Maximum errors over 25 positions of the interface.}\label{tab:layer2d}
\smallskip
\begin{tabular}{rccccc}
\toprule
& \multicolumn{2}{c}{integrating factor} & $s=1$ & central & upwind \\
\cmidrule(lr){2-3}\cmidrule(lr){4-4}\cmidrule(lr){5-5}\cmidrule(lr){6-6}
$N$ & $E_N$ & order & $E_N$ & $E_N$ & $E_N$ \\
\midrule
20 & 5.36\,e$-$2 &  & 1.75\,e$-$1 & 5.60\,e$-$1 & 1.75\,e$-$1 \\
40 & 1.40\,e$-$2 & 1.94 & 8.69\,e$-$2 & 3.60\,e$-$1 & 2.05\,e$-$1 \\
80 & 7.48\,e$-$3 & 0.90 & 2.90\,e$-$2 & 1.65\,e$-$1 & 2.14\,e$-$1 \\
160 & 3.40\,e$-$3 & 1.14 & 8.03\,e$-$3 & 5.01\,e$-$2 & 1.57\,e$-$1 \\
320 & 8.76\,e$-$4 & 1.96 & 2.06\,e$-$3 & 1.11\,e$-$2 & 9.15\,e$-$2 \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htb]
\centering
\includegraphics[width=0.72\textwidth]{figures/layer.pdf}
\caption{Example~\ref{ex:layer2d} with $m_1=m_2=0$ and $N=40$: numerical solutions along $y=0$ near the outflow boundary. The global maximum
errors are $0.013$ (integrating factor), $0.36$ (central), and $0.20$ (upwind).}\label{fig:layer}
\end{figure}

Finally, Table~\ref{tab:quantities} reports the quantities appearing in the proof of Theorem~\ref{thm:conv2d} for
Examples~\ref{ex:contrast} and~\ref{ex:var2d} (with $\kappa_P=0$). Here $K_h$ is the
maximum of $h^2\abs{\gamma_k}/\beta(P)$ over all irregular points $P$ and stencil weights. The largest weights occur at points near $\Gamma$ on the side with the smaller diffusion coefficient; straight-interface computations indicate that $K_h$ is roughly 1.3 times the diffusion ratio whenever that ratio is at least 10, and 6.7 for the maximum ratio 4.7 on $\Gamma$ in Example~\ref{ex:var2d}. For $\beta^+=10^{-3}$, the grid points in $\Omega^+$ have not yet approached $\Gamma$ closely enough to saturate this bound, so $K_h$ continues to grow with $N$. Consistent with \eqref{eq:band}, the discrete Green function sum $\norm{\mathcal B^{-1}\mathbf 1_I}_\infty$ scales linearly with $h$, with proportionality constant about 11 for $\beta^+=10^{-3}$ and at most $0.2$ in the remaining cases.

\begin{table}[htb]
\centering\small
\caption{Quantities in the proof of Theorem~\ref{thm:conv2d} for Examples~\ref{ex:contrast} and~\ref{ex:var2d}
($m_1=m_2=0$).}\label{tab:quantities}
\smallskip
\begin{tabular}{lrrrcc}
\toprule
Example & $N$ & irregular points & $K_h$ & $h^{-1}\norm{\mathcal B^{-1}\mathbf 1_I}_\infty$ & $\norm{\mathcal B^{-1}}_\infty$ \\
\midrule
\ref{ex:contrast}, $\beta^+=10^{-3}$ & 80 & 228 & 73.6 & 10.9 & 0.998 \\
 & 160 & 452 & 140 & 9.39 & 0.998 \\
 & 320 & 908 & 251 & 8.36 & 0.998 \\
\addlinespace[2pt]
\ref{ex:contrast}, $\beta^+=10$ & 80 & 228 & 12.8 & 0.0872 & 0.0807 \\
 & 160 & 452 & 12.9 & 0.0804 & 0.0807 \\
 & 320 & 908 & 12.9 & 0.0759 & 0.0807 \\
\addlinespace[2pt]
\ref{ex:contrast}, $\beta^+=10^3$ & 80 & 228 & 1227 & 0.0177 & 0.0598 \\
 & 160 & 452 & 1244 & 0.0103 & 0.0598 \\
 & 320 & 908 & 1254 & 0.00589 & 0.0598 \\
\addlinespace[2pt]
\ref{ex:var2d}, $k=1$ & 80 & 228 & 6.8 & 0.165 & 0.0966 \\
 & 160 & 452 & 6.7 & 0.158 & 0.0966 \\
 & 320 & 908 & 6.7 & 0.155 & 0.0967 \\
\addlinespace[2pt]
\ref{ex:var2d}, $k=10$ & 80 & 228 & 7.4 & 0.166 & 0.0523 \\
 & 160 & 452 & 7.1 & 0.167 & 0.0523 \\
 & 320 & 908 & 6.9 & 0.167 & 0.0523 \\
\bottomrule
\end{tabular}
\end{table}

\section{Conclusions}\label{sec:conclusions}

We have developed and analyzed an integrating factor immersed interface method on Cartesian grids for two-dimensional advection-diffusion-reaction equations with curved interfaces and nonhomogeneous jump conditions. At regular grid points, directional integrating factors produce a conservative scheme requiring only half-cell integrals of $\bc/\beta$ and preserving the M-matrix property for arbitrary mesh P\'eclet numbers in the absence of an interface. At irregular grid points, the nine-point stencil weights are obtained from a small constrained least-distance problem posed at the grid point itself. On sufficiently fine grids, this problem is solvable for every position of $\Gamma$ relative to the grid, ensuring that $-A$ is an M-matrix and yielding second-order convergence in the maximum norm uniformly with respect to the interface position. At large mesh P\'eclet numbers on resolved grids, local numerical diffusion at irregular points restores the sign conditions.

An important open problem is the case of advection from a low-diffusion subdomain toward the interface, where an interior layer thinner than $h$ can develop along part of $\Gamma$ (for example, for a divergence-free velocity field crossing a closed interface). Because the irregular-point stencils are built from local Taylor expansions, capturing such unresolved layers would require incorporating exponential basis functions into the interface stencils, which remains nontrivial for curved interfaces. Extending the analysis and implementation to time-dependent problems is also left for future work.

\section*{Acknowledgments}
The authors thank Professor Zhilin Li for his continuous support and help. He guided the doctoral studies of the first author at North
Carolina State University, and since then he has always been generous with his time and advice. The authors are also grateful to him for
reading an earlier version of this manuscript and for his encouragement.

\section*{Statements}
\noindent\textbf{Funding.} This research did not receive any specific grant.

\smallskip\noindent\textbf{Conflicts of interest.} The authors declare no conflicts of interest.

\smallskip\noindent\textbf{Author contributions.} R.~Bi: conceptualization, methodology, formal analysis, software, validation,
writing (original draft). J.~Yan: methodology (development of the method in 2020 and 2021), writing (review and editing). Both authors
have read and approved the final manuscript.

\smallskip\noindent\textbf{Data availability.} The programs that produce all tables and figures are available from the
corresponding author.

\smallskip\noindent\textbf{Use of generative AI.} During the preparation of this manuscript the first author used Claude (Anthropic) models
to polish the writing. He also used Gemini Neon to verify the content. The first author has checked all statements, proofs and numerical
results. Both authors take full responsibility for the content.

\appendix
\section{A straight interface}\label{app:flat}

In this appendix we consider the limit problem of Proposition~\ref{prop:solv}. The grid points are the points of the block
$\{-1,0,1\}^2$ with center $P=0$. Let $\bn=(n_1,n_2)$ be a unit vector and
$0\le d\le\max\{\abs{n_1},\abs{n_2}\}$. The interface is the line $\bn\cdot\bx=d$. The diffusion coefficient is $\rho$ on the
side of $P$, where $\bn\cdot\bx\le d$, and $1$ on the other side, and $\bc=0$, $\sigma=0$. We denote the points by
$\mathrm E=(1,0)$, $\mathrm N=(0,1)$, $\mathrm W=-\mathrm E$, $\mathrm S=-\mathrm N$, $\mathrm{NE}=(1,1)$, $\mathrm{SW}=-\mathrm{NE}$,
$\mathrm{SE}=(1,-1)$ and $\mathrm{NW}=-\mathrm{SE}$.

\begin{lemma}\label{lem:flat}
For every $\rho>0$ the conditions \eqref{eq:mom2d}, divided by $\rho$, have a solution $g$ with $g_k>0$ for all $\bx_k\ne P$, and their
$6\times9$ matrix $M_*(\bn,d,\rho)$ has rank six.
\end{lemma}

\begin{proof}
By symmetry we may assume $\bn=(\cos\varphi,\sin\varphi)$ with $0\le\varphi\le\pi/4$. Put $t=\tan\varphi$ and $e=d/\cos\varphi$, so
that $0\le t,e\le1$ and the interface is the line $x+ty=e$. Let $\omega=1+t^2$. The mirror image of a point $\bx=(x,y)$ is
\begin{equation*}
 \bx'=(x-\nu,y-t\nu),\qquad \nu=\frac2\omega(x+ty-e) .
\end{equation*}

\emph{Reformulation.} Let $\mathcal H$ be the space of the polynomials $Q=q_1x+q_2y+q_3(x^2-y^2)+q_4xy$. For $Q\in\mathcal H$ let
$U_Q=Q$ on the side of $P$ and
\begin{equation}\label{eq:UQ}
 U_Q(\bx)=\half(1+\rho)Q(\bx)+\half(1-\rho)Q(\bx')
\end{equation}
on the other side. The functions $U_Q$ and $\beta\,\partial_{\bn}U_Q$ are continuous, and $\Delta U_Q=0$ on both sides. Let
$\xi=\bn\cdot\bx-d$, and let $R=\frac12\xi^2$ for $\xi\le0$, $R=\frac\rho2\xi^2$ for $\xi>0$. Then $R$ and
$\beta\,\partial_{\bn}R$ are continuous and $\beta\Delta R=\rho$. The functions $1$, $R$ and $U_Q$ span the six-dimensional space of the
piecewise quadratic functions that satisfy \eqref{eq:rel2d} with $w=v=\jump f=0$. So the conditions are equivalent to
\begin{equation}\label{eq:flatmom}
 \sum_kg_k=0,\qquad \sum_kg_kU_Q(\bx_k)=0\ \text{ for }Q\in\mathcal H,\qquad \sum_kg_kR(\bx_k)=1 .
\end{equation}

\emph{It is sufficient to find numbers $p_k>0$, $\bx_k\ne P$, with $\sum p_kU_Q(\bx_k)=0$ for all $Q\in\mathcal H$.} The function
$\psi=U_Q$ with $Q=\bn\cdot\bx$ is equal to $\xi+d$ for $\xi\le0$ and to $\rho\xi+d$ for $\xi>0$. So $R$ is a strictly convex function of
$\psi$. Since $\sum p_k\psi(\bx_k)=0=\psi(P)$, Jensen's inequality gives $\varsigma:=\sum p_k(R(\bx_k)-R(P))>0$. Then $g_k=p_k/\varsigma$ for
$\bx_k\ne P$ and $g_P=-\sum p_k/\varsigma$ satisfy \eqref{eq:flatmom}. The rank is six: if a function $\alpha_1+U_Q+\alpha_2R$ vanishes at all nine
points, then $0=\sum p_k\bigl(\alpha_1+U_Q(\bx_k)+\alpha_2R(\bx_k)\bigr)-\sum p_k\bigl(\alpha_1+\alpha_2R(P)\bigr)=\alpha_2\varsigma$, so
$\alpha_2=0$, $\alpha_1=0$, and $Q$ vanishes at $\mathrm W$, $\mathrm S$, $\mathrm{NW}$ and $\mathrm{SW}$, which lie on the side of $P$. This implies $Q=0$.

It is even sufficient to find $p_k\ge0$ with $\sum p_kU_Q(\bx_k)=0$ such that the functionals $Q\mapsto U_Q(\bx_k)$ with $p_k>0$ span
the dual space of $\mathcal H$. Indeed, the cone generated by these functionals is then the whole dual space, and we can represent the
negative sum of the remaining functionals by them.

\emph{Case A: $e\ge t$.} Then $\mathrm N$, $\mathrm S$, $\mathrm{NW}$ and $\mathrm{SW}$ lie on the side of $P$. For every point $\bx=(x,y)$ and all
$Q\in\mathcal H$
\begin{align*}
 -2Q(\bx)&=\bigl(x^2-y^2-y(1+x)\bigr)Q(\mathrm N)+\bigl(x^2-y^2+y(1+x)\bigr)Q(\mathrm S)\\
 &\quad+x(1+y)Q(\mathrm{NW})+x(1-y)Q(\mathrm{SW}) .
\end{align*}
We use this for $\bx=\mathrm E$, where all four coefficients are equal to one, and for the mirror image
$\mathrm E'=(1-\nu,-t\nu)$ with $0\le\nu=2(1-e)/\omega\le2(1-t)/\omega$. Let $c_k$ denote the coefficients for $\mathrm E'$. By \eqref{eq:UQ},
\begin{equation*}
 2U_Q(\mathrm E)+\sum_kp_kQ(\bx_k)=0,\qquad p_k=\half(1+\rho)+\half(1-\rho)c_k,
\end{equation*}
where the sum is over $\mathrm N$, $\mathrm S$, $\mathrm{NW}$ and $\mathrm{SW}$. If $\abs{c_k}\le1$, then $p_k\ge\min\{1,\rho\}>0$. The coefficients are
\begin{equation*}
 (1-\nu)(1-t\nu),\quad 1-(1-t)\nu-t\nu^2,\quad 1-2(1\pm t)\nu+(1\pm t-t^2)\nu^2 .
\end{equation*}
None of them is larger than one, because $0\le\nu\le2$ and $t\nu\le2$. The first one is not smaller than $-1$. For the second one this follows from
$(1-t)\nu+t\nu^2\le2(1-t)^2(1+t)^2/\omega^2\le2$. The other two are not smaller than $-1$ because
$2-2(1\pm t)\nu+(1\pm t-t^2)\nu^2\ge0$: if $3t^2\le1$, this polynomial in $\nu$ has a positive leading coefficient and the
discriminant $4(3t^2-1)\le0$; if $3t^2>1$, then $2(1+t)\nu\le4(1-t^2)/\omega\le2$, and for the lower sign $(1-t)\nu\le\frac25$ and
$(t^2+t-1)\nu^2\le\frac{16}{25}$.

\emph{Case B: $0<t<1$, $e\le\min\{t,1-t\}$.} Then $\mathrm E$, $\mathrm N$, $\mathrm{NE}$ and $\mathrm{SE}$ lie on the other side or on the interface,
and the other four points on the side of $P$. Let $\kappa=(1+t)^2-e\omega$, $\mu=\omega-e(1+t)$ and
\begin{equation*}
\begin{aligned}
 p_{\mathrm E}&=2(t\kappa+e\mu),&\quad p_{\mathrm{NE}}&=(1-t)\kappa+(1+t)e\mu,\\
 p_{\mathrm N}&=2(t\kappa-e\mu),& p_{\mathrm{SE}}&=(1-t)\kappa-(1+t)e\mu .
\end{aligned}
\end{equation*}
A direct computation gives, with the sum over these four points,
\begin{equation*}
\begin{aligned}
 \sum p_kU_Q(\bx_k)&=\frac{2(1+t)\kappa e}\omega(q_1+tq_2)\\
 &\quad+\frac{2\rho\mu}\omega\bigl[(1+t)^2(q_1+tq_2)+2e\omega q_3+(1+t)e\omega q_4\bigr].
\end{aligned}
\end{equation*}
Since $Q(\mathrm W)=-q_1+q_3$, $Q(\mathrm S)=-q_2-q_3$, $Q(\mathrm{NW})=-q_1+q_2-q_4$ and $Q(\mathrm{SW})=-q_1-q_2+q_4$, the right-hand side is equal
to $-\sum p_kQ(\bx_k)$ over these points with
\begin{align*}
 p_{\mathrm W}&=\frac{2(1+t)\kappa et}\omega+\frac{2\rho\mu}\omega\bigl(t(1+t)^2-(1-t)e\omega\bigr),\\
 p_{\mathrm S}&=\frac{2(1+t)\kappa et}\omega+\frac{2\rho\mu}\omega\bigl(t(1+t)^2+(1+t)e\omega\bigr),\\
 p_{\mathrm{NW}}&=\frac{(1-t^2)\kappa e}\omega+\frac{\rho\mu}\omega\bigl((1-t)(1+t)^2+2e\omega\bigr),\\
 p_{\mathrm{SW}}&=\frac{(1-t^2)\kappa e}\omega+\frac{\rho\mu}\omega\bigl((1-t)(1+t)^2-2te\omega\bigr).
\end{align*}
All these numbers are positive. Indeed, $e\le\frac12$, so $\kappa\ge2t$ and $\mu\ge\omega-\frac12(1+t)>0$. By $e\le t$ and
$\omega<(1+t)^2$, $p_{\mathrm W}>0$. By $e\le1-t$ and $2t\omega<(1+t)^2$, $p_{\mathrm{SW}}>0$. Next,
$p_{\mathrm N}=2(1+t)\bigl(t-e+t^2(1-e)+e^2\bigr)>0$. Finally $p_{\mathrm{SE}}=(1-t)(1+t)^2-2e\omega+e^2(1+t)^2$ is decreasing for
$e\le\frac12$, and its values for $e=t$ and $e=1-t$ are $(1-t)(1-t^3)$ and $t(1-t)^2(3+t)$.

\emph{Case C: $1-t\le e<t$.} Then $\mathrm E$, $\mathrm N$, $\mathrm{NE}$ lie on the other side or on the interface, and we take
$p_{\mathrm E}=p_{\mathrm N}=p_{\mathrm{NE}}=1$. The points $\mathrm S$, $\mathrm W$, $\mathrm{NW}$, $\mathrm{SW}$ and $\mathrm{SE}$ lie on the side of
$P$. The functional $-(\ell_1q_1+\ell_2q_2+\ell_3q_3+\ell_4q_4)$ on $\mathcal H$ is equal to
$\sum w_kQ(\bx_k)$ over $\mathrm S$, $\mathrm W$, $\mathrm{NW}$, $\mathrm{SW}$ with
\begin{equation*}
\begin{gathered}
 w_{\mathrm S}=\ell_2+\ell_4,\quad w_{\mathrm W}=\ell_2+\ell_4-\ell_3,\\
 2w_{\mathrm{NW}}=\ell_1-\ell_2+\ell_3,\quad 2w_{\mathrm{SW}}=\ell_1-\ell_2+\ell_3-2\ell_4 .
\end{gathered}
\end{equation*}
Because of $Q(\mathrm{SE})=2Q(\mathrm S)+2Q(\mathrm W)-Q(\mathrm{NW})-2Q(\mathrm{SW})$ we may add $r>0$ to the weight of $\mathrm{SE}$ if we add
$-2r,-2r,r,2r$ to the four other weights. A number $r$ for which all five weights are positive exists if $w_{\mathrm S}$, $w_{\mathrm W}$,
$2w_{\mathrm{NW}}+w_{\mathrm S}$, $2w_{\mathrm{NW}}+w_{\mathrm W}$, $w_{\mathrm{SW}}+w_{\mathrm S}$ and $w_{\mathrm{SW}}+w_{\mathrm W}$ are positive, that is, if
the six numbers
\begin{equation}\label{eq:sixforms}
 \ell_2+\ell_4,\quad \ell_2+\ell_4-\ell_3,\quad \ell_1+\ell_4,\quad \ell_1+\ell_4+\ell_3,\quad \ell_1+\ell_2+\ell_3,\quad \ell_1+\ell_2-\ell_3
\end{equation}
are positive. For the functional $-\sum p_kU_Q(\bx_k)$ over $\mathrm E$, $\mathrm N$, $\mathrm{NE}$ let $\ell_i^*$ be the numbers
$\ell_i$ that belong to $-\sum Q(\bx_k)$, and $\ell_i'$ those that belong to $-\sum Q(\bx_k')$. By \eqref{eq:UQ},
$\ell_i=\frac12(1+\rho)\ell_i^*+\frac12(1-\rho)\ell_i'$. For $\ell^*=(2,2,0,1)$ the six numbers in \eqref{eq:sixforms} are
$(N_1,\dots,N_6)=(3,3,3,3,4,4)$. Let $L_1,\dots,L_6$ be these numbers for $\ell'$. If $\abs{L_i}\le N_i$, then the numbers for
$\ell$ are at least $\min\{1,\rho\}N_i>0$. To prove $\abs{L_i}\le N_i$ we use the nonnegative numbers $a=t-e$, $b=e-(1-t)$ and
$c=1-t$, for which $a+b+2c=1$. If we insert $t=a+b+c$, $e=b+c$ and replace the number $1$ by $a+b+2c$, then the
twelve expressions $\omega^2(N_i\pm L_i)$ become homogeneous polynomials of degree four in $a$, $b$, $c$. All their coefficients are
nonnegative, as one checks by expansion.

In each case the points with positive weights include four points for which the functionals are linearly independent. The three cases cover all
$(t,e)\in[0,1]^2$.
\end{proof}


\begin{thebibliography}{99}

\bibitem{AdamsLi2002}
L.~Adams and Z.~Li, \emph{The immersed interface/multigrid methods for interface problems}, SIAM J. Sci. Comput. 24 (2002), 463--479.

\bibitem{Aljahdaly2014}
N.~Aljahdaly, \emph{The immersed interface method for elliptic and parabolic problems with discontinuous coefficients}, Amer. J. Numer. Anal. 2 (2014), 152--166.

\bibitem{AllenSouthwell1955}
D.~N.~de~G.~Allen and R.~V.~Southwell, \emph{Relaxation methods applied to determine the motion, in two dimensions, of a viscous fluid past a fixed cylinder}, Quart. J. Mech. Appl. Math. 8 (1955), 129--145.

\bibitem{BealeLayton2006}
J.~T.~Beale and A.~T.~Layton, \emph{On the accuracy of finite difference methods for elliptic problems with interfaces}, Commun. Appl. Math. Comput. Sci. 1 (2006), 91--119.

\bibitem{BermanPlemmons1994}
A.~Berman and R.~J.~Plemmons, \emph{Nonnegative Matrices in the Mathematical Sciences}, SIAM, 1994.

\bibitem{Bi2020}
R.~Bi, \emph{Numerical Approaches for Advection-Diffusion Equations without and with an Interface}, PhD thesis, North Carolina State University, Raleigh, 2020, \texttt{https://www.lib.ncsu.edu/resolver/1840.20/38104}.

\bibitem{ChenLiPan2026}
Y.~Chen, Z.~Li and K.~Pan, \emph{FEM for interface problems with non-homogeneous jumps}, Commun. Math. Res. (2026), online, doi:10.4208/cmr.2026-0079.

\bibitem{ChouNyadjoFonga2026}
S.-H.~Chou and P.~Nyadjo Fonga, \emph{Second-order accuracy from large local errors in interface problems: a discrete Green's function analysis}, preprint, arXiv:2608.30020, 2026.

\bibitem{deFalcoORiordan2011}
C.~de~Falco and E.~O'Riordan, \emph{A parameter robust Petrov-Galerkin scheme for advection-diffusion-reaction equations}, Numer. Algorithms 56 (2011), 107--127.

\bibitem{GilbargTrudinger2001}
D.~Gilbarg and N.~S.~Trudinger, \emph{Elliptic Partial Differential Equations of Second Order}, Springer, 2001.

\bibitem{GongLiLi2008}
Y.~Gong, B.~Li and Z.~Li, \emph{Immersed-interface finite-element methods for elliptic interface problems with nonhomogeneous jump conditions}, SIAM J. Numer. Anal. 46 (2008), 472--495.

\bibitem{HuangLi1999}
H.~Huang and Z.~Li, \emph{Convergence analysis of the immersed interface method}, IMA J. Numer. Anal. 19 (1999), 583--608.

\bibitem{Ilin1969}
A.~M.~Il'in, \emph{Differencing scheme for a differential equation with a small parameter affecting the highest derivative}, Math. Notes 6 (1969), 596--602.

\bibitem{KelloggTsan1978}
R.~B.~Kellogg and A.~Tsan, \emph{Analysis of some difference approximations for a singular perturbation problem without turning points}, Math. Comp. 32 (1978), 1025--1039.

\bibitem{LRU1966}
O.~A.~Ladyzhenskaya, V.~Ja.~Rivkind and N.~N.~Ural'tseva, \emph{The classical solvability of diffraction problems}, Trudy Mat. Inst. Steklov. 92 (1966), 116--146 (in Russian).

\bibitem{LawsonHanson1995}
C.~L.~Lawson and R.~J.~Hanson, \emph{Solving Least Squares Problems}, SIAM, 1995.

\bibitem{LeVequeLi1994}
R.~J.~LeVeque and Z.~Li, \emph{The immersed interface method for elliptic equations with discontinuous coefficients and singular sources}, SIAM J. Numer. Anal. 31 (1994), 1019--1044.

\bibitem{LiIto2001}
Z.~Li and K.~Ito, \emph{Maximum principle preserving schemes for interface problems with discontinuous coefficients}, SIAM J. Sci. Comput. 23 (2001), 339--361.

\bibitem{LiIto2006}
Z.~Li and K.~Ito, \emph{The Immersed Interface Method: Numerical Solutions of PDEs Involving Interfaces and Irregular Domains}, SIAM, 2006.

\bibitem{LiuZheng2013}
J.~Liu and Z.~Zheng, \emph{IIM-based ADI finite difference scheme for nonlinear convection-diffusion equations with interfaces}, Appl. Math. Model. 37 (2013), 1196--1207.

\bibitem{PanXuLi2026}
K.~Pan, H.~Xu and Z.~Li, \emph{Analysis of harmonic average method for interface problems with discontinuous solutions and fluxes}, Int. J. Numer. Anal. Model. 23 (2026), 390--407.

\bibitem{RoosStynesTobiska2008}
H.-G.~Roos, M.~Stynes and L.~Tobiska, \emph{Robust Numerical Methods for Singularly Perturbed Differential Equations}, 2nd ed., Springer, 2008.

\bibitem{ScharfetterGummel1969}
D.~L.~Scharfetter and H.~K.~Gummel, \emph{Large-signal analysis of a silicon Read diode oscillator}, IEEE Trans. Electron Devices 16 (1969), 64--77.

\bibitem{UhZapata2025}
M.~Uh~Zapata, R.~Itza~Balam and S.~Jerez, \emph{An immersed interface method for nonlinear convection-diffusion equations with interfaces}, Partial Differ. Equ. Appl. Math. 15 (2025), 101250.

\bibitem{Varga2000}
R.~S.~Varga, \emph{Matrix Iterative Analysis}, 2nd ed., Springer, 2000.

\bibitem{Weynans2026}
L.~Weynans, \emph{Convergence of a Cartesian method for interface elliptic problems}, in: Recent Advances on Two-Phase Flows, Fluid-Structure Interactions, Interface Problems, and Applications, ICIAM2023 Springer Series, Springer, 2026, 161--189.

\bibitem{Zhou2026}
H.~Zhou, \emph{On the convergence of interface-augmented finite difference methods for elliptic interface problems}, preprint, arXiv:2612.13951, 2026.

\end{thebibliography}
\end{document}